\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Fclass}{\mathcal{F}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\ex}{\mathrm{e}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\capgap}{\Delta_n}
\title{A sharp horizon cutoff for the two-choice prophet\\
inequality with increasing hazard rate}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A decision maker may accept at most two of \(n\) independent observations
from a known continuous nonnegative distribution with log-concave survival
function and positive finite mean. We determine when the exponential law
minimizes the ratio of the optimal expected reward to the expected sum of
the two largest observations. For every \(n\ge5\), the minimum is
\(b_n/(2H_n-1)\), where \(H_n\) is the harmonic number and \(b_n\) is the
two-choice Bellman value for standard exponential observations. Positive
rescalings of the exponential law are the only minimizers. A single
piecewise linear transformation of an exponential variable gives strictly
smaller ratios at both \(n=3\) and \(n=4\). The proof fixes the optimal
exponential policy and compares its reward with the prophet's after
capping each observation. Strict comparison at every positive finite
cap yields uniqueness up to scale through an integral representation
of the inverse cumulative hazard. For \(n\ge24\), a single bound on the
expected index of the second acceptance suffices. For \(5\le n\le23\)
we combine concavity with certified interval bounds.
\end{abstract}



\section{Introduction}

A decision maker with two available selections faces a tradeoff at each
arrival. Accepting a reward replaces the option of taking two future
rewards by the option of taking one. When the distribution is known,
dynamic programming prices this change in capacity. How much does the
decision maker lose, in the worst case, to a prophet who can wait until
all the rewards are known?

We study this question for independent observations from a common law
with increasing hazard rate, understood in the weak sense of log-concave
survival. The exponential law has constant hazard rate. Every law in our
class can be obtained by applying an increasing concave function to an
exponential observation. This makes the exponential law a natural
candidate for the worst case, but concavity alone does not determine
how the ratio changes. In fact, a small reduction in the slope of the
transformation above a single level improves the prophet's relative
performance at horizons three and four. We show that this effect
disappears at horizon five.

\subsection{Model and result}

Let \(\Fclass\) consist of continuous distribution functions \(F\) on
\(\mathbb R\) supported on \([0,\infty)\), with positive finite mean and
log-concave survival function \(\overline F=1-F\). Equivalently,
\(-\log\overline F\) is convex with the convention \(-\log 0=+\infty\).
This formulation allows a positive lower endpoint and a finite upper
endpoint.

Let \(X_1,\ldots,X_n\) be independent with common law \(F\in\Fclass\).
The horizon and \(F\) are known in advance. A policy chooses
\(\delta_i\in\{0,1\}\) measurably with respect to
\(\sigma(X_1,\ldots,X_i)\), with \(\sum_i\delta_i\le2\) almost surely.
Writing \(X_{1:n}\le\cdots\le X_{n:n}\) for the order statistics, define
for \(n\ge2\)
\[
 V_2(n,F)=\sup_{\delta}\E\sum_{i=1}^n\delta_i X_i,
 \qquad
 P_2(n,F)=\E[X_{n:n}+X_{n-1:n}].
\]
Both values are finite and positive. Write \(E\) for a standard exponential
random variable and \(H_n=\sum_{j=1}^n 1/j\), with \(H_0=0\). Starting
from \(a_0=b_0=0\), define
\begin{equation}\label{eq:ab}
 a_{m+1}=a_m+\ex^{-a_m},\qquad
 b_{m+1}=b_m+\ex^{a_m-b_m}\qquad(m\ge0).
\end{equation}
For \(n\ge2\) let \(r_n=b_n/(2H_n-1)\).

\begin{theorem}\label{thm:main}
For every integer \(n\ge5\),
\begin{equation}\label{eq:ratio}
 \inf_{F\in\Fclass}\frac{V_2(n,F)}{P_2(n,F)}
 = r_n=\frac{b_n}{2H_n-1}.
\end{equation}
Equality holds precisely for the laws of \(\lambda E\) with \(\lambda>0\).
For \(n=3\) and \(n=4\), the law \(F_Y\in\Fclass\) of
\begin{equation}\label{eq:Y}
 Y=\frac9{10}E+\frac1{10}\min\{E,3/5\}
\end{equation}
satisfies \(V_2(n,F_Y)/P_2(n,F_Y)<r_n\).
\end{theorem}

For \(n=2\) both agents take both observations and the ratio is one for
every law. Thus five is the first nontrivial horizon at which the
exponential law is extremal. The lower bound in \eqref{eq:ratio} is
attained as a worst-case guarantee by a single policy in cumulative
hazard coordinates. It requires only the two sequences in \eqref{eq:ab}
and evaluation of the cumulative hazard at each arrival.

\subsection{Related work}

Kennedy \cite{kennedy} studied prophet inequalities for multiple
stopping times and independent nonnegative observations. In the
unrestricted i.i.d.\ model, Jiang, Ma and Zhang \cite{jiang} characterize
the tight guarantee for adaptive policies at fixed horizon and capacity
through a coverage problem. Brustle, Perez-Salazar and Verdugo
\cite{brustle} formulate the worst-case ratio as an infinite-dimensional
linear program in quantile space and derive large-horizon bounds from
a system of differential equations. For two selections, Fang \cite{fang}
compares the unrestricted finite-horizon ratios with their limiting
value. Restricting the distribution can change both the value of the
optimization problem and the structure of its minimizers. For one
selection, Goldenshluger, Malinovsky and Zeevi \cite{goldenshluger}
develop a game formulation for sharp single-threshold guarantees that
also accommodates distributional restrictions.

The increasing-hazard assumption arises in posted pricing. With two
identical items and unit-demand buyers, a threshold for accepting a value
acts as a posted price, and total accepted value is welfare.
Braun, Buttkus and Kesselheim \cite{braun} obtain asymptotically optimal
welfare guarantees for multiple items under monotone hazard rates,
including a relative loss of order \(1/\log n\) for dynamic pricing.
Kong and Murthy \cite{kong} study multiunit i.i.d.\ selection as the
horizon grows and characterize performance in terms of the extreme
value index. Theorem~\ref{thm:main} optimizes over the entire class
\(\Fclass\) separately at each horizon \(n\ge5\). It also gives the
leading constant in the worst-case relative loss
(Corollary~\ref{cor:asymptotic}).

\subsection{Proof strategy}

We first solve the exponential problem and keep its decisions fixed.
For each cap \(t\), we value every selected exponential observation \(x\)
at \(\min\{x,t\}\). The central comparison is strict at every positive
finite cap, although the two sides agree at the uncapped limit after
normalization. Section~\ref{sec:transport} integrates these comparisons
against the slopes of an inverse cumulative hazard. Strictness singles
out the linear transformations through the origin.

Section~\ref{sec:capacity} bounds the online loss from capping by counting
observations that arrive while a choice is still available. Binomial
thinning controls how quickly the prophet's loss can decay as the cap
increases. Comparing these estimates at one cap suffices for all larger
caps, and concavity covers the smaller ones.
Section~\ref{sec:large} verifies the resulting scalar
condition for \(n\ge24\). Section~\ref{sec:short} treats the remaining
horizons down to five by comparing chords and tangents.
Section~\ref{sec:sharp} solves the online problem afresh for
\eqref{eq:Y}. Section~\ref{sec:consequences} gives the asymptotic loss
and discusses further questions. Appendix~\ref{app:cert} contains the
integer certificate for the finite inequalities.

\section{From exponential observations to increasing hazard rates}
\label{sec:transport}

\subsection{The reference policy}

For a nonnegative integrable reward \(Z\), let \(f_m\) and \(v_m\) denote
the optimal expected rewards from \(m\) independent copies of \(Z\)
with one and two choices available, respectively. Put
\(L_Z(d)=\E[(Z-d)_+]\). Starting with \(f_0=v_0=0\), we have
\begin{equation}\label{eq:dp}
 \begin{aligned}
 f_{m+1}&=\E\max\{f_m,Z\}=f_m+L_Z(f_m),\\
 v_{m+1}&=\E\max\{v_m,Z+f_m\}=v_m+L_Z(v_m-f_m).
 \end{aligned}
\end{equation}
Indeed, independence makes the continuation values deterministic.
The first term in each maximum is the value of rejecting the current
observation. Accepting earns the current reward and leaves zero or one
choice. Taking the better action and then following an optimal
continuation realizes the values by induction. Both thresholds are
nonnegative since \(v_m\ge f_m\ge0\).

For \(Z=E\), \(L_E(d)=\ex^{-d}\) for \(d\ge0\), so \(f_m=a_m\) and
\(v_m=b_m\). Write
\[
 c_m=b_m-a_m,\qquad p_m=\ex^{-a_m},\qquad q_m=\ex^{-c_m}.
\]
Our reference policy accepts an observation with \(m\) draws to follow
if it is at least \(a_m\) with one choice available or at least \(c_m\)
with two choices available. It stops upon using the last choice.
Since \(c_1=a_0=0\), it selects exactly two observations when \(n\ge2\).

Let \(I\) be the set of indices selected by this policy on independent
standard exponentials \(E_1,\ldots,E_n\), and let \(T\) index the two
largest. The mean maximum is
\[
 \int_0^\infty \bigl[1-(1-\ex^{-s})^n\bigr]\dd s
 =\int_0^1\frac{1-u^n}{1-u}\dd u=H_n.
\]
The gap between the largest and second largest observations is the
length of the set of levels exceeded exactly once. Its expectation is
\(\int_0^\infty n\ex^{-s}(1-\ex^{-s})^{n-1}\dd s=1\). Hence
\begin{equation}\label{eq:values}
 \E\sum_{i\in I} E_i=b_n,\qquad
 P_n:=\E\sum_{i\in T} E_i=2H_n-1.
\end{equation}
In particular \(r_n=b_n/P_n\) for \(n\ge2\). For \(n\ge3\),
\(0<r_n<1\). There is strict loss, for instance, when the first draw
lies in \((c_{n-1},c_{n-1}+1)\) and the next two both exceed
\(c_{n-1}+1\), an event of positive probability.

\subsection{A strict comparison for capped rewards}

For \(t\ge0\) put
\[
 A_n(t)=\E\sum_{i\in I}\min\{E_i,t\},\qquad
 B_n(t)=\E\sum_{i\in T}\min\{E_i,t\}.
\]
The set \(I\) always depends on the original observations. Only their
payoffs are capped. This distinction makes both functions concave in
\(t\), with value zero at the origin. Also \(B_n(t)\le2t\).

\begin{proposition}\label{prop:cap}
For \(n\ge5\) and \(0<t<\infty\),
\begin{equation}\label{eq:cap}
 \capgap(t):=A_n(t)-r_n B_n(t)>0.
\end{equation}
\end{proposition}

We prove Proposition~\ref{prop:cap} in
Sections~\ref{sec:capacity}--\ref{sec:short}. We first show why the
comparison gives both the bound and the equality cases.

\begin{proof}[Proof of Theorem~\ref{thm:main} for \(n\ge5\), assuming
Proposition~\ref{prop:cap}]
For \(F\in\Fclass\), set
\[
 \ell=\inf\{x\ge0:F(x)>0\},\qquad
 u=\sup\{x\ge0:F(x)<1\}.
\]
The upper endpoint \(u\) may be infinite. On \([\ell,u)\) the cumulative
hazard \(\Lambda=-\log(1-F)\) is continuous, nondecreasing and convex.
It vanishes at \(\ell\), is positive to its right and tends to infinity
as \(x\uparrow u\). For \(\ell<x<y<u\) the secant slope on \([x,y]\)
is at least \(\Lambda(x)/(x-\ell)>0\). Thus \(\Lambda\) is strictly
increasing on \([\ell,u)\). Its inverse
\(g\colon[0,\infty)\to[\ell,u)\) is continuous, increasing and concave,
the last assertion following by applying \(g\) to the convexity
inequality for \(\Lambda\).

We may realize \(X_i=g(E_i)\), since
\(\Prob(g(E_i)>x)=\ex^{-\Lambda(x)}\) for \(\ell\le x<u\).
The decision maker observes \(\Lambda(X_i)=E_i\) upon arrival and can
therefore implement \(I\). The prophet still selects \(T\).

To decompose \(g\), let \(h(s)=g'_+(s)\) for \(s>0\). Concavity makes
\(h\) finite, nonnegative and nonincreasing there. On
\([\epsilon,x]\), \(0<\epsilon<x\), the endpoint sums for \(h\) bound
\(g(x)-g(\epsilon)\) from both sides by the secant slope inequalities.
Passing to the integral and then sending \(\epsilon\downarrow0\) gives
\(g(x)=g(0)+\int_0^x h(s)\dd s\), even if \(h\) is unbounded near zero.
Let \(\lambda=\lim_{s\to\infty}h(s)\). For \(v>\lambda\), write \(t(v)\)
for the length of the initial interval \(\{s>0:h(s)>v\}\), which is
finite and may be zero. Integrating the levels of \(h-\lambda\) yields
\begin{equation}\label{eq:mixture}
 g(x)=g(0)+\lambda x+
       \int_\lambda^\infty\min\{x,t(v)\}\dd v.
\end{equation}

All terms in \eqref{eq:mixture} are nonnegative. Apply Tonelli's theorem
to the sums over \(I\) and \(T\) separately. Each expectation is at most
\(n\E X_1\), so we may subtract to obtain
\begin{align*}
 V_2(n,F)-r_n P_2(n,F)
 &\ge \E\sum_{i\in I}g(E_i)-r_n\E\sum_{i\in T}g(E_i)\\
 &=2(1-r_n)g(0)+\lambda(b_n-r_nP_n)
   +\int_\lambda^\infty\capgap(t(v))\dd v.
\end{align*}
The linear term vanishes. Proposition~\ref{prop:cap} and
\(\capgap(0)=0\) make the integral nonnegative. Equality forces
\(g(0)=0\) and \(t(v)=0\) for almost every \(v>\lambda\). By
\eqref{eq:mixture}, \(g(x)=\lambda x\) for every \(x\ge0\), with
\(\lambda>0\) by the positive mean assumption. Conversely, scaling by
\(\lambda>0\) multiplies both values in \eqref{eq:values} by \(\lambda\),
as follows for the online value from \eqref{eq:dp}. This proves the claim.
\end{proof}

\section{One sufficient inequality for all caps}\label{sec:capacity}

The online and prophet losses from capping are both small for large
\(t\). We compare them after multiplying by \(\ex^t\). The rescaled
online loss has a uniform upper bound, while the rescaled prophet loss
is nondecreasing.

\subsection{The time of the second acceptance}

For the reference policy with \(m\) draws, let \(J_m\) and \(K_m\) be
the expected numbers of draws made with at least one choice still
available, starting with one and two choices, respectively. We count the
draw on which the last choice is used. Thus \(K_n\) is the expected
index of the second acceptance for \(n\ge2\). Conditioning on the first
decision gives \(J_0=K_0=0\) and
\begin{equation}\label{eq:JK}
 \begin{aligned}
 J_{m+1}&=1+(1-p_m)J_m,\\
 K_{m+1}&=1+(1-q_m)K_m+q_m J_m.
 \end{aligned}
\end{equation}
Let \(R_i\) be the event that at least one choice is available just
before observation \(i\). Then \(\{i\in I\}\subseteq R_i\), and \(R_i\)
is independent of \(E_i\). Consequently
\begin{equation}\label{eq:online-loss}
 \begin{aligned}
 b_n-A_n(t)
 &=\E\sum_{i\in I}(E_i-t)_+\\
 &\le\sum_{i=1}^n\Prob(R_i)\E[(E_i-t)_+]=K_n\ex^{-t}.
 \end{aligned}
\end{equation}

\subsection{Thinning the exceedances}

Let \(D_n(z)=\E\min\{2,N\}\) for \(N\) binomial with parameters \(n,z\).
Counting the cases of zero and one success gives
\begin{equation}\label{eq:D}
 D_n(z)=2-2(1-z)^n-nz(1-z)^{n-1}.
\end{equation}
The number of the two largest observations above level \(s\) equals
the number of exceedances capped at two. Integration over levels gives
\begin{equation}\label{eq:BC}
 \begin{aligned}
 B_n(t)&=\int_0^t D_n(\ex^{-s})\dd s,\\
 C_n(t):=P_n-B_n(t)&=\int_0^\infty D_n(\ex^{-t-s})\dd s.
 \end{aligned}
\end{equation}
Retain each success independently with probability \(\alpha\in(0,1]\).
The new count capped at two is at least the number retained among the
first \(\min\{2,N\}\) original successes. Taking expectations gives
\(D_n(\alpha z)\ge\alpha D_n(z)\). With \(\alpha=\ex^{-(t-u)}\) in
\eqref{eq:BC}, we obtain
\begin{equation}\label{eq:thin}
 C_n(t)\ge\ex^{-(t-u)}C_n(u)\qquad(t\ge u\ge0).
\end{equation}

\subsection{Choosing the comparison level}

The simple bound \(B_n(t)\le2t\) gives
\(\ex^t C_n(t)\ge\ex^t(P_n-2t)\). For \(n\ge3\) the right-hand side
is maximized at
\[
 s_n=\frac{P_n-2}{2}=H_n-\frac32>0.
\]
At this level the same comparison also controls small caps by
concavity.

\begin{lemma}\label{lem:scalar}
Let \(n\ge3\). If
\begin{equation}\label{eq:scalar}
 K_n\ex^{-s_n}<2r_n,
\end{equation}
then \(\capgap(t)>0\) for every \(0<t<\infty\).
\end{lemma}

\begin{proof}
By \eqref{eq:online-loss} and \eqref{eq:scalar},
\(A_n(s_n)>b_n-2r_n=2r_n s_n\). For \(0<t\le s_n\), concavity gives
\[
 A_n(t)\ge\frac{t}{s_n}A_n(s_n)>2r_n t\ge r_n B_n(t).
\]
For \(t\ge s_n\), use \(C_n(s_n)\ge P_n-2s_n=2\) and
\eqref{eq:thin} to obtain
\[
 b_n-A_n(t)\le K_n\ex^{-t}
 <2r_n\ex^{-(t-s_n)}\le r_n C_n(t).
\]
Now \(b_n=r_nP_n\) gives the desired comparison.
\end{proof}

\section{The scalar inequality for horizons of at least 24}
\label{sec:large}

\begin{lemma}\label{lem:bounds}
Put \(x_m=\ex^{a_m}\) and \(y_m=2\ex^{c_m}\). For every \(m\ge1\),
\begin{equation}\label{eq:bounds}
 m+1\le y_m\le x_m\le m+1+H_m,\qquad
 J_m\le\frac{x_m}{2},\qquad K_m\le\frac{2x_m}{3}.
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:ab},
\(x_{m+1}=x_m\ex^{1/x_m}\ge x_m+1\), so \(x_m\ge m+1\) from \(x_0=1\).
For \(0\le z\le1\), the exponential series gives
\(\ex^z\le1+z+z^2\), since
\(\sum_{k\ge2}1/k!\le\sum_{k\ge2}2^{1-k}=1\). Hence
\[
 x_{m+1}\le x_m+1+1/x_m\le x_m+1+1/(m+1).
\]
Summing yields the upper bound on \(x_m\).

We claim \(c_m\le a_m-\log 2\) for \(m\ge1\). This holds at \(m=1\)
since \(c_1=0\) and \(a_1=1\). The function \(z\mapsto z+\ex^{-z}\)
is nondecreasing on \([0,\infty)\), and \(c_m\ge0\) by the value
interpretation. Thus the induction step is
\[
 c_{m+1}=c_m+\ex^{-c_m}-p_m
 \le a_m-\log 2+2p_m-p_m=a_{m+1}-\log 2.
\]
It follows that \(y_m\le x_m\) and \(q_m\ge2p_m=2/x_m\). In turn,
\[
 y_{m+1}=y_m\ex^{q_m-p_m}\ge y_m(1+q_m/2)=y_m+1.
\]
Since \(y_1=2\), this proves \(y_m\ge m+1\).

Finally \(J_1=K_1=1\) and \(x_1=\ex>2\). Assuming the two bounds on
\(J_m,K_m\) at \(m\ge1\), \eqref{eq:JK} gives
\begin{align*}
 J_{m+1}
 &\le1+(1-1/x_m)x_m/2=(x_m+1)/2\le x_{m+1}/2,\\
 K_{m+1}
 &\le1+2x_m/3-q_m x_m/6
 \le 2(x_m+1)/3\le 2x_{m+1}/3.
\end{align*}
This closes the induction.
\end{proof}

\begin{proposition}\label{prop:large}
Condition~\eqref{eq:scalar} holds for every \(n\ge24\).
\end{proposition}

\begin{proof}
First suppose \(n\ge100\). We use the elementary inequalities
\begin{equation}\label{eq:constants}
 \begin{gathered}
  5.187<H_{100}<5.188,\qquad \log 101<4.616,\qquad \log 100>4.6,\\
  \log 2<0.7,\qquad \ex^{-0.93}>0.394,\qquad \ex^{-5}<1/125.
 \end{gathered}
\end{equation}
All finite decimals denote exact rationals. Appendix~\ref{app:cert}
verifies these bounds, including the last one for use in
Section~\ref{sec:short}. Integrating \(1/x\) on unit intervals shows
that \(H_n-\log(n+1)\) increases and \(H_n-\log n\) decreases.
Evaluating the bounds at \(100\) gives
\[
 0.57<H_n-\log n<0.59.
\]
Lemma~\ref{lem:bounds} yields
\begin{equation}\label{eq:blog}
 b_n=\log(x_n y_n/2)\ge 2\log(n+1)-\log 2.
\end{equation}
Combining \eqref{eq:blog} with the harmonic number estimates gives
\[
 r_n>\frac{2\log n-0.7}{2\log n+0.18}>0.9,
 \qquad
 \frac{\ex^{s_n}}{n}>\ex^{-0.93}>0.394.
\]
The sequence \((1+H_n)/n\) decreases because \(n/(n+1)<1+H_n\).
Using \eqref{eq:bounds}, we conclude that
\begin{align*}
 \frac{K_n}{n}
 &\le\frac23\left(1+\frac{1+H_n}{n}\right)
 <\frac23\left(1+\frac{6.188}{100}\right)\\
 &<2(0.9)(0.394)<\frac{2r_n\ex^{s_n}}{n}.
\end{align*}
This proves \eqref{eq:scalar} for \(n\ge100\).

For the remaining horizons, the certificate in Appendix~\ref{app:cert}
uses \eqref{eq:ab} and \eqref{eq:JK} to verify
\begin{equation}\label{eq:test-scalar}
 2b_n-P_n K_n\ex^{-s_n}>\frac{1}{1000}
 \qquad(24\le n\le99).
\end{equation}
Dividing by \(P_n>0\) proves \eqref{eq:scalar} on this range.
\end{proof}

Lemma~\ref{lem:scalar} and Proposition~\ref{prop:large} prove
Proposition~\ref{prop:cap} for \(n\ge24\).

\section{Capped rewards at horizons 5 through 23}\label{sec:short}

Fix \(5\le n\le23\). We first compare the losses for \(t\ge5\).
For \(0\le t\le5\) we use the exact reward recursions at a finite set
of caps and control the intervals between them by concavity.

\subsection{Caps at least five}

For integers \(k\ge0\), \(\min\{2,k\}\ge k-\binom{k}{2}\). Counting
pairs of binomial successes yields
\(D_n(z)\ge nz-\binom n2 z^2\). Integration in \eqref{eq:BC} gives,
for \(t\ge5\),
\[
 C_n(t)\ge n\ex^{-t}\left(1-\frac{(n-1)\ex^{-t}}4\right)
 >\frac{19}{20}n\ex^{-t},
\]
where \(n-1\le22\) and \(\ex^{-5}<1/125\) by \eqref{eq:constants}.
The certificate in Appendix~\ref{app:cert} gives
\begin{equation}\label{eq:test-tail}
 \frac{19}{20}n b_n-P_n K_n>\frac1{100}
 \qquad(5\le n\le23).
\end{equation}
Thus \(K_n<(19/20)n r_n\), and \eqref{eq:online-loss} implies
\(b_n-A_n(t)<r_n C_n(t)\). This proves \eqref{eq:cap} for \(t\ge5\).

\subsection{Evaluating the capped rewards}

Expanding \eqref{eq:D} and integrating term by term in \eqref{eq:BC}
gives
\begin{equation}\label{eq:Bpoly}
 B_n(t)=\sum_{j=1}^n (2-j)(-1)^{j+1}\binom nj
               \frac{1-\ex^{-jt}}{j}.
\end{equation}
Indeed, the two nonconstant terms in \eqref{eq:D} contribute
\(2(-1)^{j+1}\binom nj\) and \(-n(-1)^{j-1}\binom{n-1}{j-1}\)
to the coefficient of \(z^j\).

For a threshold \(d\ge0\), integration against the exponential density
gives
\begin{equation}\label{eq:G}
 G(d,t):=\E\bigl[\min\{E,t\}\ind_{\{E\ge d\}}\bigr]
 =\begin{cases}
 t\ex^{-d},&t\le d,\\
 (1+d)\ex^{-d}-\ex^{-t},&t>d.
 \end{cases}
\end{equation}
Let \(U_m(t)\) be the expected capped reward of the reference policy
starting with one choice. Extend \(A_m(t)\) to \(m=0,1\) by using the
same policy with two initial choices. Starting with \(U_0(t)=A_0(t)=0\),
conditioning on the first observation gives
\begin{equation}\label{eq:UA}
 \begin{aligned}
 U_{m+1}(t)&=(1-p_m)U_m(t)+G(a_m,t),\\
 A_{m+1}(t)&=(1-q_m)A_m(t)+q_m U_m(t)+G(c_m,t).
 \end{aligned}
\end{equation}
In the second line an acceptance leaves one choice and a rejection
leaves two. The probabilities \(p_m,q_m\) are unchanged even when
the cap lies below the corresponding threshold.

\subsection{Comparing chords and tangents}

Set \(u_i=i/8\) for \(0\le i\le40\). For \(5\le n\le23\) and
\(0\le i<40\), Appendix~\ref{app:cert} verifies
\begin{equation}\label{eq:test-grid}
 P_n A_n(u_{i+1})-
 b_n\left(B_n(u_i)+\frac18D_n(\ex^{-u_i})\right)>\frac1{1000}.
\end{equation}
The expression in parentheses is the height at \(u_{i+1}\) of the
tangent to \(B_n\) at \(u_i\), by \eqref{eq:BC}. At zero we use the
right derivative.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:cap}]
At \(u_0=0\) both rewards vanish. Suppose
\(P_n A_n(u_i)\ge b_n B_n(u_i)\) and write
\(t=u_i+\theta/8\) with \(0<\theta\le1\). Concavity of \(A_n\)
and \eqref{eq:test-grid} give
\begin{align*}
 P_n A_n(t)
 &\ge(1-\theta)P_n A_n(u_i)+\theta P_n A_n(u_{i+1})\\
 &> b_n\left(B_n(u_i)+\frac{\theta}{8}D_n(\ex^{-u_i})\right)\\
 &\ge b_n B_n(t).
\end{align*}
The last inequality follows from concavity of \(B_n\). Taking
\(\theta=1\) proves the induction hypothesis for the next interval,
so strict comparison holds on \((0,5]\). The tail estimate covers
\([5,\infty)\), and Section~\ref{sec:large} covers every larger horizon.
\end{proof}

\section{Sharpness of the horizon cutoff}\label{sec:sharp}

The reference policy need not be optimal after an increasing concave
transformation. To show that the exponential law fails to minimize the
ratio at horizons three and four, we must bound the \emph{optimal}
reward for the transformed observations.

\begin{proof}[Proof of Theorem~\ref{thm:main} for \(n=3,4\)]
The map in \eqref{eq:Y} has slope one up to \(3/5\) and slope \(9/10\)
thereafter. It is continuous and strictly increasing, and
\(0.9E\le Y\le E\). Thus \(F_Y\) is continuous and has positive finite
mean. Inverting the map gives its cumulative hazard
\[
 \Lambda_Y(x)=
 \begin{cases}
 0,&x<0,\\
 x,&0\le x\le3/5,\\
 (x-0.06)/0.9,&x>3/5.
 \end{cases}
\]
The pieces join continuously with nondecreasing slopes, so
\(F_Y\in\Fclass\). Integrating the survival function from \(d\) to
infinity gives
\begin{equation}\label{eq:LY}
 L_Y(d)=
 \begin{cases}
 \ex^{-d}-0.1\ex^{-3/5},&0\le d\le3/5,\\
 0.9\ex^{-(d-0.06)/0.9},&d>3/5.
 \end{cases}
\end{equation}

Use \eqref{eq:dp} with \(Z=Y\), so \(v_n=V_2(n,F_Y)\). The
transformation preserves order, whence the prophet value is
\[
 W_n:=P_2(n,F_Y)=0.9P_n+0.1B_n(3/5).
\]
Using \eqref{eq:Bpoly} and \eqref{eq:LY}, the integer certificate in
Appendix~\ref{app:cert} gives
\begin{equation}\label{eq:test-sharp}
 b_n W_n-v_nP_n>\frac1{2000}\qquad(n=3,4).
\end{equation}
Since \(W_nP_n>0\), we have \(v_n/W_n<r_n\) at both horizons.
\end{proof}

\section{Consequences and further questions}\label{sec:consequences}

The finite-horizon formula also determines the leading loss uniformly
over the class, allowing the reward distribution to vary with \(n\).

\begin{corollary}\label{cor:asymptotic}
Let \(\gamma\) be Euler's constant. As \(n\to\infty\),
\[
 \sup_{F\in\Fclass}\left(1-\frac{V_2(n,F)}{P_2(n,F)}\right)
 =\frac{2\gamma-1+\log 2}{2\log n}
   +O\!\left(\frac{1}{(\log n)^2}\right).
\]
\end{corollary}

\begin{proof}
By \eqref{eq:bounds}, both \(x_n\) and \(y_n\) equal
\(n+O(\log n)\). Hence
\(b_n=\log(x_n y_n/2)=2\log n-\log 2+O((\log n)/n)\).
The estimate \(H_n=\log n+\gamma+O(1/n)\) follows by bounding
\(\gamma\) between \(H_n-\log(n+1)\) and \(H_n-\log n\).
Substituting in \((P_n-b_n)/P_n\) and using
Theorem~\ref{thm:main} gives the expansion.
\end{proof}

The law in \eqref{eq:Y} separates the two short horizons from the
exponential regime. Determining the exact infima at these horizons
remains a separate question. One candidate family to study consists of
inverse cumulative hazards with a single change of slope. The
decomposition \eqref{eq:mixture} makes the payoff of a policy fixed in
exponential coordinates linear in the mixture weights, but optimizing
the policy takes a
supremum of these linear functions. Thus the decomposition alone does
not reduce the minimization to a single change of slope.

For more than two choices, the thinning argument in \eqref{eq:thin}
still applies if the binomial count is capped at the number of choices.
It would be useful to determine whether each fixed capacity has a
horizon beyond which only exponential laws minimize the ratio.

\section*{Acknowledgments}

\paragraph{Data and code availability.}
The proof uses no external data. The Python code in
Appendix~\ref{app:cert} requires only the standard library.

\appendix
\section{An integer certificate for the finite inequalities}\label{app:cert}

Table~\ref{tab:checks} lists the comparisons by range. Each bound is a
strict lower bound on the left-hand side of the indicated inequality.
The program also checks the elementary numerical bounds in
\eqref{eq:constants}.

\begin{table}[htbp]
 \centering
 \caption{The 857 strict comparisons in the finite part of the proof.}
 \label{tab:checks}
 \small
 \renewcommand{\arraystretch}{1.2}
 \begin{tabular}{llrr}
 \hline
 Inequality & Range & Tests & Lower bound\\
 \hline
 \eqref{eq:test-scalar} & \(24\le n\le99\) & 76 & \(1/1000\)\\
 \eqref{eq:test-tail} & \(5\le n\le23\) & 19 & \(1/100\)\\
 \eqref{eq:test-grid} & \(5\le n\le23,\ 0\le i<40\) & 760 & \(1/1000\)\\
 \eqref{eq:test-sharp} & \(n=3,4\) & 2 & \(1/2000\)\\
 \hline
 \end{tabular}
\end{table}

\subsection{Enclosure rules}

A pair of integers \((l,h)\) represents the closed interval
\([l/S,h/S]\), with \(S=10^{40}\). Python integers have arbitrary
precision. Addition and subtraction use the extreme endpoint sums and
differences. Multiplication forms all four endpoint products and rounds
the minimum down and the maximum up after division by \(S\). Division
by a positive integer also rounds outwards, and powers use repeated
multiplication. The comparison \texttt{x < y} succeeds only if
the upper endpoint of \(x\) is strictly below the lower endpoint of
\(y\). Thus every successful comparison certifies a strict inequality
between the enclosed real numbers.

The function \texttt{E} encloses \(\ex^{-x}\). It checks
\(0\le x\le10\) and handles zero exactly. On this interval the absolute
error of the degree \(100\) Taylor polynomial about zero is at most
\[
 \frac{10^{101}}{101!}<\frac1S,
\]
since the absolute value of the derivative of order \(101\) is at most
one. At an endpoint \(x=a/S\), start at \(w=1\) and replace \(w\) by
\(1-xw/j\) for \(j=100,99,\ldots,1\). Each step reverses the order of
the endpoints of the running interval. The final interval encloses the
polynomial at \(a/S\). Since the exponential \(\ex^{-x}\) decreases
with \(x\), the lower bound comes from the right input endpoint and
the upper bound from the left. Expanding each exterior endpoint by one
unit of \(1/S\) covers the Taylor remainder.

\subsection{Correspondence with the recursions}

The list \texttt{rows} uses \(c_{m+1}=c_m+q_m-p_m\) and stores
\(a_m,c_m,p_m,q_m,b_m,2H_m-1,K_m\) in that order. The sixth entry is
used only for \(m\ge2\). The function \texttt{prophet} evaluates
\eqref{eq:Bpoly} and \eqref{eq:D} with \(z=\ex^{-t}\), using \(z^j\)
for \(\ex^{-jt}\). The function \texttt{gain} implements \eqref{eq:G}.
If the intervals for \(d\) and \(t\) overlap, it returns the smallest
interval containing both computed branches. In \eqref{eq:UA} the update
of \(A\) precedes that of \(U\), so the former uses the one-choice
value from the preceding horizon. For \eqref{eq:LY} all branch
comparisons are strict. We use \(v_1=f_1\) exactly to set the threshold
for two draws to zero. These rules ensure by induction that each
computed interval contains the quantity occurring in the proof.

\subsection{Complete program}

Run the following code with Python 3.8 or later and assertions enabled.
The program uses no floating-point operations.
\begingroup
\footnotesize
\begin{verbatim}
"""Integer interval certificate for the two-choice exponential cutoff. Run without -O."""
from math import comb, factorial

if not __debug__:
    raise RuntimeError("Run without -O")
S = 10**40
assert S * 10**101 < factorial(101)


def ceildiv(x, y):
    return -((-x) // y)


class I:
    # Closed interval [l/S, h/S]. All stored endpoints are integers.
    def __init__(self, l, h):
        assert type(l) is type(h) is int and l <= h
        self.l, self.h = l, h

    def __add__(x, y):
        return I(x.l + y.l, x.h + y.h)

    def __sub__(x, y):
        return I(x.l - y.h, x.h - y.l)

    def __mul__(x, y):
        p = [a*b for a in (x.l, x.h) for b in (y.l, y.h)]
        return I(min(p)//S, ceildiv(max(p), S))

    def __truediv__(x, d):
        assert type(d) is int and d > 0
        return I(x.l//d, ceildiv(x.h, d))

    def __pow__(x, k):
        assert type(k) is int and k >= 0
        y = one
        for _ in range(k):
            y = y*x
        return y

    def __lt__(x, y):
        return x.h < y.l


def R(a, b=1):
    return I(a*S, a*S)/b


zero, one, two = R(0), R(1), R(2)


def E(x):
    # exp(-x) by the degree 100 Taylor polynomial at each endpoint.
    assert 0 <= x.l <= x.h <= 10*S
    if x.h == 0:
        return one

    def poly(a):
        l = h = S
        for j in range(100, 0, -1):
            l, h = S-ceildiv(a*h, j*S), S-(a*l)//(j*S)
        return l, h

    return I(poly(x.h)[0]-1, poly(x.l)[1]+1)


def prophet(n, z):
    # Capped prophet at z = exp(-t), and its derivative in t.
    value = zero
    for j in range(1, n+1):
        coef = (2-j)*(-1)**(j+1)*comb(n, j)
        value = value + R(coef)*(one-z**j)/j
    slope = two-two*(one-z)**n-R(n)*z*(one-z)**(n-1)
    return value, slope


# Entry m stores a_m, c_m, exp(-a_m), exp(-c_m), b_m, P_m, K_m.
rows = []
a = c = J = K = H = zero
for m in range(101):
    p, q = E(a), E(c)
    rows.append((a, c, p, q, a+c, two*H-one, K))
    if m == 100:
        break
    a, c = a+p, c+q-p
    J, K = one+(one-p)*J, one+(one-q)*K+q*J
    H = H + R(1, m+1)
    if 24 <= m+1 <= 99:
        b, P = a+c, two*H-one
        assert R(1, 1000) < two*b-P*K*E(H-R(3, 2))

assert R(5187, 1000) < H < R(5188, 1000)
assert R(1, 100) < E(R(46, 10))
assert E(R(4616, 1000)) < R(1, 101)
assert E(R(7, 10)) < R(1, 2)
assert R(394, 1000) < E(R(93, 100))
assert E(R(5)) < R(1, 125)
print("Constants and single test for n = 24..99 passed")


def gain(d, p, t, z):
    # E[min(E_1,t) 1{E_1 >= d}], p = exp(-d), z = exp(-t).
    left, right = p*t, p*(one+d)-z
    if t < d:
        return left
    if d < t:
        return right
    return I(min(left.l, right.l), max(left.h, right.h))


for n in range(5, 24):
    b, P, K = rows[n][4:]
    assert R(1, 100) < R(19*n, 20)*b-P*K

for i in range(40):
    u, t = R(i, 8), R(i+1, 8)
    w, z = E(u), E(t)
    U = A = zero
    for n in range(1, 24):
        a, c, p, q = rows[n-1][:4]
        A = (one-q)*A+q*U+gain(c, q, t, z)
        U = (one-p)*U+gain(a, p, t, z)
        if n >= 5:
            b, P = rows[n][4:6]
            B, D = prophet(n, w)
            assert R(1, 1000) < P*A-b*(B+D/8)
print("Tail and 760 tangent tests for n = 5..23 passed")


def stoploss(x):
    assert x.l >= 0
    if x < R(3, 5):
        return E(x)-E(R(3, 5))/10
    assert R(3, 5) < x
    return R(9, 10)*E((R(10)*x-R(3, 5))/9)


v = f = zero
for n in range(1, 5):
    # With one draw the two values coincide exactly.
    d = zero if n == 2 else v-f
    f, v = f+stoploss(f), v+stoploss(d)
    if n >= 3:
        b, P = rows[n][4:6]
        Y = R(9, 10)*P+prophet(n, E(R(3, 5)))[0]/10
        assert R(1, 2000) < b*Y-v*P
print("Strict counterexamples at n = 3, 4 passed")
\end{verbatim}
\endgroup

\bibliographystyle{plain}
\bibliography{refs}
\end{document}